\documentclass[11pt,a4paper]{article}
\usepackage[inner=26mm,outer=26mm,top=25mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,microtype,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{RGB}{20,57,79}
\definecolor{link}{RGB}{12,82,104}
\hypersetup{colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
pdftitle={The possible numbers of common zeros of spherical harmonics},pdfauthor={},pdfsubject={Transversal and finite common zero sets of two spherical harmonics}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\theoremstyle{remark}
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\PP}{\mathbb P}
\newcommand{\HH}{\mathcal H}\newcommand{\TT}{\mathcal T}
\newcommand{\dd}{\mathrm d}\newcommand{\ii}{\mathrm i}\newcommand{\re}{\operatorname{Re}}\newcommand{\im}{\operatorname{Im}}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\E}{\mathbf E}
\newcommand{\sect}[1]{\section{\texorpdfstring{\color{ink}}{}#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}{\LARGE\bfseries\color{ink} The possible numbers of common zeros\\[2pt] of spherical harmonics\par}\end{center}
\begin{abstract}
Two real spherical harmonics of degrees \(a\) and \(b\) on \(S^2\) whose common zeros are transversal have \(2m\) of them, where \(m\le ab\) by Bezout's theorem and \(m\) has the parity of \(ab\). We show that there is only one further
restriction: if the degrees are equal, also \(m\ge a\). All other values occur. We also determine the
possible sizes of finite common zero sets without transversality; for equal degrees \(n\) they are \(2,4,\dots,2n^2\). These main theorems are formalized in Lean~4 and were checked with Comparator. Section~\ref{sec:higher} is not formalized. It treats \(s\)
harmonics on \(S^s\), \(s\ge3\), where Bezout's theorem and the parity are the only restrictions.
\end{abstract}

\sect{The answer}\label{sec:intro}

Let \(u\) and \(v\) be real spherical harmonics of degrees \(a,b\ge1\) on the unit sphere \(S^2\subset\R^3\). A common zero is
\emph{transversal} if the differentials of \(u\) and \(v\) at this point are linearly independent. Common zeros come in antipodal pairs, so their number is even if it is finite.

\begin{theorem}\label{main}
Let \(a,b\ge1\). The numbers of common zeros of two harmonics of degrees \(a\) and \(b\) whose common zeros are all transversal are exactly the numbers \(2m\) with
\[m\equiv ab\pmod2,\qquad m\le ab,\qquad\text{and}\quad m\ge a\ \text{ if }a=b .\]
\end{theorem}

The upper bound is Bezout's theorem and the parity comes from complex conjugation. So the case of equal degrees is the only
exception to the rule that everything allowed by these two restrictions occurs. We also drop transversality.

\begin{theorem}\label{finite}
Let \(a,b\ge1\). The numbers of points of finite common zero sets of two harmonics of degrees \(a\) and \(b\) are exactly the numbers \(2m\) with
\(0\le m\le ab\) if \(a\ne b\) and \(ab\) is even, and with \(1\le m\le ab\) otherwise.
\end{theorem}

\begin{center}\small
\begin{tabular}{@{}lllllll@{}}\toprule
degrees&2, 2&2, 3&3, 3&3, 4&3, 5&4, 4\\\midrule
transversal&4, 8&0, 4, 8, 12&6, 10, 14, 18&0, 4, \dots, 24&2, 6, \dots, 30&8, 12, \dots, 32\\
finite&2, 4, 6, 8&0, 2, \dots, 12&2, 4, \dots, 18&0, 2, \dots, 24&2, 4, \dots, 30&2, 4, \dots, 32\\\bottomrule
\end{tabular}
\end{center}

The examples can be given explicitly. On \(S^2\) put \(z=x_3\) and \(x_1+\ii x_2=s\,e^{\ii\phi}\), \(s=\sqrt{1-z^2}\). Let \(P_b\) be the Legendre polynomial. For \(0\le k\le b\) the function \(s^kP_b^{(k)}(z)\cos k\phi\) is a spherical harmonic of degree
\(b\). For \(\alpha=(\alpha_0,\dots,\alpha_b)\in\R^{b+1}\) let
\begin{equation}\label{valpha}v_\alpha=\sum_{k=0}^b\alpha_k\,p_k(z)\cos k\phi,\qquad p_k(z)=s^kP_b^{(k)}(z) .\end{equation}

\begin{theorem}\label{explicit}
Let \(1\le a\le b\), and let \(m\le ab\) be an integer with \(m\ge a\) if \(a=b\), \(m\ge1\) if \(ab\) is odd, and \(m\ge0\) otherwise. For some \(\alpha\) the harmonics \(P_a(z)\) and \(v_\alpha\) have
exactly \(2m\) common zeros. If \(m\equiv ab\pmod2\), then \(\alpha\) can be chosen so that they are transversal.
\end{theorem}

If \(a\ne b\), this uses that \(P_a\) and \(P_b\) have no common zero except \(0\). Stieltjes asked this in 1890, and Deng~\cite{D1} has recently proved it.

\begin{theorem}[{Deng~\cite{D1}}]\label{deng}
If \(a\ne b\), then \(P_a\) and \(P_b\) have no common zero except \(0\).
\end{theorem}

\noindent
The theorem also follows from the irreducibility of Legendre polynomials~\cite{D2}. Nguyen-Dang~\cite[Corollary~6.2]{ND} proved more: no two different polynomials among \(P_n\) and \(P_n'\), \(n\ge1\), have
a common zero except \(0\); that paper also reports Lean proofs of the irreducibility. By another method, Kadets and Mangoubi~\cite{KM} showed that a zero \(\ne0\) of \(P_n\) is a zero of at most \(2n\) Legendre
polynomials. We need only Theorem~\ref{deng}, and our formal proof of it follows~\cite{D1}.

\paragraph{Background.}
This paper continues~\cite{CZ}. Gichev~\cite{G} proved that two harmonics of degree \(n\) on \(S^2\) with finitely many common zeros have at most \(2n^2\) of them, and conjectured the lower
bound \(2n\), zeros being counted with multiplicity. Akhiezer and Kazarnovskii~\cite{AK} studied the average number of common zeros and asked for the
minimum. The lower bound was proved in~\cite{CZ}, for a weight that is smaller than the multiplicity at singular zeros. That paper also contains the minimum
for two harmonics of any degrees on \(S^2\) and for \(s\) harmonics of equal degree on \(S^s\). What is new here is that
all intermediate values occur, the answer without transversality, and the minimum for different degrees on \(S^s\), \(s\ge3\). We have not found these results in the literature, but the search was limited.

\sect{The bounds}\label{sec:bounds}

Let \(S=\R[x_1,x_2,x_3]\), and let \(S_d\) be the space of forms of degree \(d\), \(\dim S_d=\frac12(d+1)(d+2)\). A real spherical harmonic of degree \(n\) is the restriction to \(S^2\) of a form \(u\in S_n\) with \(\Delta u=0\), and we do not distinguish between them.

\begin{lemma}\label{transv}
Let \(u,v\in S\) and \(x\in S^2\). The differentials of \(u|_{S^2}\) and \(v|_{S^2}\) at \(x\) are linearly independent if and only if \(x\), \(\nabla u(x)\), \(\nabla v(x)\) are linearly independent.
\end{lemma}
\begin{proof}
The differentials are dependent if and only if they have a common kernel, that is, if some \(w\ne0\) is orthogonal to \(x\), \(\nabla u(x)\) and \(\nabla v(x)\).
\end{proof}

For every polynomial \(F\) let
\[\E[F]=\int_{\R^3}F(x)\,e^{-\lvert x\rvert^2/2}\,\dd x .\]
If \(F\) is a form of degree \(d\), this is its mean value over \(S^2\) times a positive constant that depends only on \(d\).

\begin{lemma}\label{orth}
If \(u\in S_n\) is harmonic, then \(\E[uh]=0\) for every polynomial \(h\) of degree less than \(n\). Moreover \(\E[F^2]>0\) for every polynomial \(F\ne0\).
\end{lemma}
\begin{proof}
Spherical harmonics of degree \(n\) are orthogonal to polynomials of smaller degree. The second claim is clear.
\end{proof}

\begin{lemma}\label{coprime}
Two harmonics \(u\in S_a\), \(v\in S_b\) with finitely many common zeros on \(S^2\) have no common factor of positive degree.
\end{lemma}
\begin{proof}
Suppose that \(g\) is a common factor of positive degree, \(u=gu'\) and \(v=gv'\). If \(g\) took both signs, it would vanish on a curve. So we may assume that \(g\ge0\), and \(\E[g\,u'^2]=\E[u\,u']=0\), since \(\deg u'<\deg u\). Hence \(u'=0\), and \(u=0\). In the
same way \(v=0\). But then all points are common zeros.
\end{proof}

Let \(u\in S_a\), \(v\in S_b\), \(a,b\ge1\). For \(c\in\R^3\) let \(\ell=c\cdot x\), and let \(A\) be the quotient of \(S\) by the ideal generated by \(u\), \(v\) and \(\ell-1\). We do not distinguish between a polynomial and its image in \(A\).
We call \(c\) \emph{admissible} if
\begin{enumerate}
\item[(i)] \(\dim A=ab\);
\item[(ii)] every element of \(A\) is the image of a form of degree \(a+b-1\);
\item[(iii)] a form is \(0\) in \(A\) if and only if it lies in the ideal \((u,v)\);
\item[(iv)] \(\ell(x)\ne0\) for every common zero \(x\in S^2\).
\end{enumerate}

\begin{lemma}\label{algebra}
\begin{enumerate}
\item[(a)] If \(u\) and \(v\) have no common factor of positive degree, there is an admissible \(c\).
\item[(b)] Let \(a=b=n\ge2\), let \(u,v\) be harmonic and \(c\) admissible. There is a linear functional \(\lambda\colon A\to\R\) with \(\lambda(F)=\E[F]\) for all \(F\in S_{2n-2}\).
\item[(c)] If \(c\) is admissible and the set of common zeros is finite, their number is twice the number of homomorphisms of algebras \(A\to\R\).
\item[(d)] If all common zeros are transversal, then for every homomorphism \(\chi\colon A\to\R\) there is an \(s\in A\) with \(\chi(s)\ne0\) and \(sy=0\) for all \(y\in\ker\chi\).
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The sequence \(0\to S(-a-b)\to S(-a)\oplus S(-b)\to S\to S/(u,v)\to0\) is exact. It gives \(\dim(S/(u,v))_d=ab\) for \(d\ge a+b-2\), and it shows that \(S/(u,v)\) has depth \(1\). So some real linear form \(\ell\) is not a zero divisor modulo \((u,v)\).
Multiplication by \(\ell\) is injective, hence bijective, from degree \(d\) to degree \(d+1\) for \(d\ge a+b-2\). Every polynomial is a sum of
forms, so (ii) holds. If a form \(F\) is \(0\) in \(A\), comparing homogeneous components in
\(F\in(u,v)+(\ell-1)S\) shows that \(\ell^jF\in(u,v)\) for some \(j\), and then \(F\in(u,v)\). This is (iii), and (i) follows. If \(\ell\) vanished at a common zero \(x\), then evaluation at \(x\) would vanish on all forms of degree \(a+b\), which is absurd.

(b) The forms of degree \(2n-2\) in \((u,v)\) are \(pu+qv\) with \(p,q\in S_{n-2}\), and \(\E\) vanishes on them by Lemma~\ref{orth}. So by (iii) \(\lambda\) is well defined on the image of \(S_{2n-2}\), and it can be extended to \(A\).

(c) The homomorphisms \(A\to\R\) are the evaluations at points \(y\in\R^3\) with \(u(y)=v(y)=0\) and \(\ell(y)=1\). By (iv) they correspond to the pairs \(\pm x\) of common zeros.

(d) Let \(\chi\) be the evaluation at \(y\), and let \(\mathcal N\) be its kernel in \(A\). By Lemma~\ref{transv} the differentials of \(u\), \(v\) and \(\ell\) at \(y\) are linearly independent, since \(\nabla u(y)\) and \(\nabla v(y)\) are orthogonal to \(y\) and \(\ell(y)=1\).
Therefore \(\mathcal N=\mathcal N^2\), and \(\mathcal N\) is generated by an idempotent \(1-s\).
\end{proof}

\begin{lemma}\label{count}
Let \(A\) be a finite-dimensional commutative algebra over \(\R\), and let \(N\) be the number of homomorphisms \(A\to\R\). Suppose that each of them has the property from Lemma~\ref{algebra}(d). Then \(N\le\dim A\) and \(N\equiv\dim A\pmod2\). If \(\lambda\)
is a linear functional on \(A\) and \(V\subset A\) is a subspace with \(\lambda(v^2)>0\) for all \(v\in V\), \(v\ne0\), then \(2\dim V\le\dim A+N\).
\end{lemma}
\begin{proof}
\(A\) is a product of local algebras. By assumption those with residue field \(\R\) are equal to \(\R\), and there are \(N\) of them. Let \(C\) be the product of the others. All residue fields of \(C\) are isomorphic to \(\C\), and by
Hensel's lemma \(C\) contains an element \(j\) with \(j^2=-1\). So \(C\) is a complex vector space, and its real dimension \(\dim A-N\) is even. Let \(T\) be the space of all \(v\in V\cap C\) with \(jv\in V\). For \(v\in T\) we have
\(\lambda(v^2)+\lambda((jv)^2)=0\), so \(v=0\). Since \(V\cap C\) has codimension at most \(N\) in \(V\), and \(jv\in V\) is at most \(\dim A-\dim V\) further conditions, we get \(0=\dim T\ge\dim V-N-(\dim A-\dim V)\).
\end{proof}

\begin{prop}\label{bounds}
Let \(u\), \(v\) be harmonics of degrees \(a,b\ge1\).
\begin{enumerate}
\item[(a)] If all common zeros on \(S^2\) are transversal, there are \(2m\) of them with \(m\equiv ab\pmod2\), \(m\le ab\), and \(m\ge a\) if \(a=b\).
\item[(b)] If the set of common zeros on \(S^2\) is finite, it has \(2m\) points with \(m\le ab\).
\end{enumerate}
\end{prop}
\begin{proof}
Transversal zeros are isolated, so in (a) there are also finitely many common zeros. By Lemma~\ref{coprime} we can apply Lemma~\ref{algebra}. Let \(m\) be the number of homomorphisms \(A\to\R\). They are linearly independent, so \(m\le ab\), and there are \(2m\) common zeros. In (a)
Lemma~\ref{count} gives \(m\equiv ab\pmod2\). Let \(a=b=n\). If \(n=1\), then \(m\) is odd, so \(m\ge1\). If \(n\ge2\), let \(V\) be the image of \(S_{n-1}\) in \(A\). For \(g\in S_{n-1}\) we have \(\lambda(g^2)=\E[g^2]\), which is positive unless \(g=0\). So \(\dim V=\frac12n(n+1)\), and
Lemma~\ref{count} gives \(n(n+1)\le n^2+m\).
\end{proof}

\sect{Explicit pairs}\label{sec:explicit}

Let \(1\le a\le b\). The zeros of \(P_a\) are simple and lie in \((-1,1)\). For \(\alpha\in\R^{b+1}\) and a zero \(z\) of \(P_a\) let
\[g_{z,\alpha}=\sum_{k=0}^b\alpha_k\,p_k(z)\,T_k,\]
where \(T_k\) is the Chebyshev polynomial with \(T_k(\cos\phi)=\cos k\phi\). On the circle of height \(z\) we have \(v_\alpha=g_{z,\alpha}(\cos\phi)\).
Call a real polynomial \emph{tame} if it has no multiple zeros in \([-1,1]\), and let \(\TT\subset\R^{b+1}\) be the set of all \(\alpha\) for which all \(g_{z,\alpha}\), \(P_a(z)=0\), are tame.
For \(\alpha\in\TT\) let \(A(\alpha)\) be the total number of
zeros of these polynomials in \((-1,1)\), and let \(E(\alpha)\) be the number of zeros \(z\) of \(P_a\) with \(g_{z,\alpha}(1)=0\).

\begin{lemma}\label{legendre}
Let \(1\le a\le b\).
\begin{enumerate}
\item[(i)] \(P_a\) has \(a\) different zeros, they are simple and lie in \((-1,1)\). Let \(z\) be one of them, and \(p_k=p_k(z)\). Then \(p_b\ne0\). For \(0\le k<b\) the numbers \(p_k\) and \(p_{k+1}\) are not both zero. If \(p_{k+1}=0\), \(0\le k<b\), then \(p_kp_{k+2}<0\).
\item[(ii)] The linear map from \(\R^{b+1}\) to \(\R^a\) that sends \(\alpha\) to the values \(g_{z,\alpha}(1)\), \(P_a(z)=0\), is onto.
\end{enumerate}
\end{lemma}
\begin{proof}
The statement about the zeros is well known. Differentiate Legendre's equation for \(P_b\) \(k\) times and multiply by \(s^k\). This gives, with \(t=z/s\),
\begin{equation}\label{rec}p_{k+2}=2(k+1)\,t\,p_{k+1}-(b-k)(b+k+1)\,p_k,\qquad k\ge0 .\end{equation}
The derivative \(P_b^{(b)}\) is a nonzero constant, so \(p_b\ne0\). If two consecutive numbers vanished, all later ones would vanish too. The statement about signs is~\eqref{rec} with the middle term
equal to \(0\). For (ii) read~\eqref{rec} from the top, starting with \(p_{b+1}=0\). It gives \(p_{b-j}(z)=p_b(z)\,R_j(t)\), \(0\le j\le b\), with polynomials \(R_j\) of degree \(j\) that do not depend on
\(z\). The \(a\le b\) numbers \(t\) are different, and \(T_k(1)=1\). So the values of a polynomial of degree less than \(a\) at these points can be prescribed.
\end{proof}

\begin{lemma}\label{tame}
Let \((\alpha,\beta)\ne(0,0)\) be real and \(k\ge0\). The polynomial \(\alpha T_k+\beta T_{k+1}\) is tame. If \(\alpha\beta\le0\), then \(\alpha T_k+\beta T_{k+2}\) is tame.
\end{lemma}
\begin{proof}
Let \(l=k+1\) or \(l=k+2\). A multiple zero \(\cos\phi\) with \(0<\phi<\pi\) would be a common zero of \(f=\alpha\cos k\phi+\beta\cos l\phi\) and \(f'\). Then
\[0=2\,(l\cos k\phi\sin l\phi-k\sin k\phi\cos l\phi)=(l-k)\sin(k+l)\phi+(k+l)\sin(l-k)\phi .\]
For an integer \(N\ge1\) the equation \(\sin N\psi=-N\sin\psi\) implies \(\sin\psi=0\), because \(\lvert\sin N\psi\rvert<N\lvert\sin\psi\rvert\) if \(N\ge2\) and \(\sin\psi\ne0\). For \(l=k+1\) put \(\psi=\phi\)
and \(N=2k+1\); this case is impossible. For \(l=k+2\) put \(\psi=2\phi\) and \(N=k+1\); this leaves only \(\phi=\pi/2\). But
\(f(\pi/2)=(\alpha-\beta)\cos(k\pi/2)\) and \(f'(\pi/2)=-(k\alpha-l\beta)\sin(k\pi/2)\). If \(\alpha\beta\le0\), then \(\alpha-\beta\ne0\), and \(k\alpha-l\beta\ne0\) for \(k\ge1\), so these two
numbers are not both \(0\).

At \(c=1\) we have \(T_j(1)=1\) and \(T_j'(1)=j^2\). If \(\alpha+\beta=0\), then \(\alpha k^2+\beta l^2=\alpha(k^2-l^2)\ne0\). The point \(c=-1\) is similar, since \(T_j(-c)=(-1)^jT_j(c)\).
\end{proof}

\begin{lemma}\label{zonal}
Let \(\alpha\in\TT\). The harmonics \(P_a(z)\) and \(v_\alpha\) have exactly \(2(A(\alpha)+E(\alpha))\) common zeros. If \(E(\alpha)=0\), they are transversal.
\end{lemma}
\begin{proof}
The common zeros lie on the \(a\) circles of height \(z\), \(P_a(z)=0\), where \(g_{z,\alpha}(\cos\phi)=0\). A zero of \(g_{z,\alpha}\) in \((-1,1)\) gives two points of this circle, and a zero at \(1\) or \(-1\) gives one. Since \(P_b\) is even or odd,
\begin{equation}\label{reflect}g_{-z,\alpha}(c)=(-1)^bg_{z,\alpha}(-c).\end{equation}
So there are as many zeros at \(-1\) as at \(1\), namely \(E(\alpha)\). If \(E(\alpha)=0\), the common zeros are transversal: there \(P_a'(z)\ne0\), and the derivative of \(v_\alpha\) along the circle is \(-\sin\phi\;g_{z,\alpha}'(\cos\phi)\ne0\).
\end{proof}

\begin{lemma}\label{steps}
Let \(m\) be an integer that is at most \(ab\) and at least the number of common zeros of \(P_a\) and \(P_b\). There is an \(\alpha\in\TT\) with \(E(\alpha)\le1\) and \(A(\alpha)+E(\alpha)=m\). If \(m\equiv ab\pmod2\), there is one with \(E(\alpha)=0\) and \(A(\alpha)=m\).
\end{lemma}
\begin{proof}
Call \(\alpha\in\TT\) \emph{regular} if \(E(\alpha)=0\), and let \(B(\alpha)\) be the number of zeros of all \(g_{z,\alpha}\) in \([-1,1]\), so that \(B=A+2E\) by~\eqref{reflect}. Simple zeros are stable, so \(\TT\) is open and
\begin{equation}\label{semi}A(\alpha)\le A(\beta)\le B(\beta)\le B(\alpha)\qquad\text{for }\beta\text{ close to }\alpha .\end{equation}
In particular, \(A\) is constant near a regular point.

Suppose that \(A(\alpha)+E(\alpha)\ne m\) for all \(\alpha\in\TT\) with \(E(\alpha)\le1\). We claim that \emph{every \(\alpha\in\TT\) has a neighbourhood in which either \(A(\beta)<m\) for all regular \(\beta\), or \(A(\beta)>m\) for all regular \(\beta\).}
By Lemma~\ref{legendre}(ii) we can complete the functions \(\alpha\mapsto g_{z,\alpha}(1)\) to linear coordinates on \(\R^{b+1}\). Take a cube around \(\alpha\) in \(\TT\), with faces parallel to the coordinate hyperplanes. Any two
regular points of the cube can be joined in it by a path that changes the coordinates one after another; its vertices are regular, and on each edge at most one of the functions vanishes, in at most
one point. At regular points \(A\) is locally constant and different from \(m\). If exactly one function vanishes at \(\beta\), then \(B(\beta)=A(\beta)+2\), and \(A(\beta)+1\ne m\). By~\eqref{semi} the values of \(A\)
near \(\beta\) lie between \(A(\beta)\) and \(A(\beta)+2\). So at regular points near \(\beta\), where \(A\ne m\), they do not lie on both sides of \(m\), and \(A\) stays on the same side of \(m\) along the whole path.

Hence \(\TT\) is the union of two open sets, one for each alternative. They are disjoint, because regular points are dense. Let \(e_0,\dots,e_b\) be
the standard basis, and consider
\begin{align*}
C_k&=\{\gamma e_k+\gamma'e_{k+1}:\gamma,\gamma'>0\},&&0\le k<b,\\
K_k&=\{e_k+\delta((1-t)e_{k-1}+te_{k+1}):0\le t\le1\},&&1\le k<b .
\end{align*}
On \(C_k\) all \(g_{z,\alpha}\) are tame by Lemmas~\ref{legendre}(i) and~\ref{tame}. On \(K_k\) they are tame if \(\delta>0\) is small. Indeed, if \(p_k\ne0\), then \(g_{z,\alpha}\) is a small perturbation of
\(p_kT_k\). If \(p_k=0\), then it is a combination of \(T_{k-1}\) and \(T_{k+1}\) whose coefficients have opposite signs or one of which is zero, so Lemma~\ref{tame} applies again. The segment \(K_k\) meets \(C_{k-1}\) and
\(C_k\). Hence the union of all these sets is a connected subset of \(\TT\), and one of the two alternatives holds on all of it.

But \(C_0\) contains \(e_0+\eta e_1\) for small \(\eta>0\). There \(g_{z,\alpha}=p_0+\eta p_1T_1\) has no zeros in \([-1,1]\) if \(p_0=P_b(z)\ne0\), and only the zero \(0\) if \(p_0=0\). So this point is regular, and \(A\) is the number of common zeros of \(P_a\) and \(P_b\), which is at most \(m\).
Similarly, \(C_{b-1}\) contains \(\eta e_{b-1}+e_b\), where \(g_{z,\alpha}\) is close to \(p_bT_b\) and has \(b\) zeros, all in \((-1,1)\). This point is also regular, and \(A=ab\ge m\). This is a contradiction, and the first claim is proved.

Let \(m\equiv ab\pmod2\), and let \(\alpha\) be as in the first claim. If \(E(\alpha)=0\), there is nothing to prove. Otherwise \(A(\alpha)=m-1\) and \(B(\alpha)=m+1\). Take a regular \(\beta\)
close to \(\alpha\). Then \(m-1\le A(\beta)\le m+1\), and \(A(\beta)\equiv ab\equiv m\) by Lemma~\ref{zonal} and Proposition~\ref{bounds}(a). So \(A(\beta)=m\).
\end{proof}

\begin{proof}[Proof of Theorems~\ref{explicit} and~\ref{main}]
By Theorem~\ref{deng} the number of common zeros of \(P_a\) and \(P_b\) is \(a\) if \(a=b\), it is \(1\) if \(a\ne b\) and \(ab\) is odd, and \(0\) otherwise. So Theorem~\ref{explicit} follows from Lemmas~\ref{steps} and~\ref{zonal}. The bounds in Theorem~\ref{main} are
Proposition~\ref{bounds}(a), and all values occur by Theorem~\ref{explicit}.
\end{proof}

\sect{Finite common zero sets}\label{sec:finite}

\begin{lemma}\label{pole}
Let \(1\le k\le n\), and let \(w=x_1+\ii x_2=s\,e^{\ii\phi}\). For some \(\delta>0\) the real and the imaginary part of
\[h=w^k\bigl(P_n^{(k)}(z)+\delta\,w\,P_n^{(k+1)}(z)\bigr)\]
are spherical harmonics of degree \(n\) with exactly \(2(n-k+1)\) common zeros.
\end{lemma}
\begin{proof}
The functions \(w^kP_n^{(k)}(z)\) are complex spherical harmonics of degree \(n\). Both parts vanish at the poles. If \(w\ne0\) and \(h=0\), then \(\im w\,P_n^{(k+1)}(z)=0\). The polynomials \(P_n^{(k)}\) and \(P_n^{(k+1)}\) have no common zeros in
\((-1,1)\), so \(w\) is real, and
\[P_n^{(k)}(z)\pm\delta\sqrt{1-z^2}\,P_n^{(k+1)}(z)=0 .\]
For small \(\delta\) this equation has, for each sign, exactly one solution near each of the \(n-k\) zeros of \(P_n^{(k)}\), and no others, because these zeros are simple and lie in \((-1,1)\). Altogether there are
\(2+2(n-k)\) common zeros.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{finite}]
The upper bound is Proposition~\ref{bounds}(b). If there are no common zeros, the pair is transversal, and Theorem~\ref{main} gives \(a\ne b\) and \(ab\) even.
By Theorem~\ref{explicit} all remaining values occur, except \(1\le m<n\) for \(a=b=n\). For these take \(k=n+1-m\) in Lemma~\ref{pole}.
\end{proof}

In the last example the pole is a zero of order \(k\) of both harmonics. By~\cite[Theorem~1.1]{CZ} something like this is necessary: if \(k_p\) and \(l_p\) are the orders of \(u\) and \(v\) at a common zero \(p\), then
\(\sum_p\gcd(k_p,l_p)\ge2n\).

\sect{Spheres of higher dimension (not formalized)}\label{sec:higher}

This section is not used elsewhere, and its results have been proved only in this text. Let \(s\ge2\), and let \(u_1,\dots,u_s\) be real spherical harmonics of degrees \(n_1,\dots,n_s\ge1\) on the unit sphere \(S^s\subset\R^{s+1}\). The system is \emph{transversal} if at each common zero the
differentials of \(u_1,\dots,u_s\) are linearly independent; a system without common zeros is transversal.

\begin{theorem}\label{higher}
Let \(s\ge3\) and \(D=n_1\cdots n_s\). The numbers of common zeros of transversal systems of degrees \(n_1,\dots,n_s\) are exactly the numbers \(2m\) with \(0\le m\le D\) and \(m\equiv D\pmod2\).
\end{theorem}

On \(S^1\) there is no freedom at all: a harmonic of degree \(n\) has \(2n\) zeros. Let \(\HH_n\) be the space of real harmonic forms of degree \(n\) in \(s+1\) variables, \(\HH_n^\C\) its complexification, and
\(V=\HH_{n_1}\times\dots\times\HH_{n_s}\). A dot denotes the complex bilinear product on \(\C^{s+1}\).

\begin{lemma}\label{jets}
Let \(s\ge2\), \(n\ge1\), and let \(x\in\C^{s+1}\) be different from \(0\).
\begin{enumerate}
\item[(a)] Some \(u\in\HH_n^\C\) does not vanish at \(x\). If \(y\in\C^{s+1}\) is not proportional to \(x\), then the functionals \(u\mapsto u(x)\) and
\(u\mapsto u(y)\) on \(\HH_n^\C\) are not proportional.
\item[(b)] If \(\tau\in\C^{s+1}\) is not proportional to \(x\), then the functionals \(u\mapsto u(x)\) and \(u\mapsto\dd u_x(\tau)\) are linearly independent.
\end{enumerate}
\end{lemma}
\begin{proof}
Let \(N=\{\zeta\in\C^{s+1}:\zeta\cdot\zeta=0\}\). For \(\zeta\in N\) the form \((\zeta\cdot x)^n\) in \(x\) is harmonic. Since \(s\ge2\), the quadratic form
\(\zeta\cdot\zeta\) is irreducible. So the ring of polynomial functions on \(N\) is a domain, and no linear form except \(0\) vanishes on \(N\).
This gives the first claim. If \((\zeta\cdot x)^n=c\,(\zeta\cdot y)^n\) on \(N\), then the product of the forms \(\zeta\cdot(x-c'y)\) over all \(c'\) with
\(c'^n=c\) vanishes on \(N\), so \(x=c'y\) for one of them. If \(\alpha(\zeta\cdot x)^n+\beta n(\zeta\cdot x)^{n-1}(\zeta\cdot\tau)=0\) on \(N\), then
\(\alpha x+\beta n\tau=0\), and \(\alpha=\beta=0\).
\end{proof}

\begin{prop}\label{upper}
If a transversal system has \(2m\) common zeros, then \(m\le D\) and \(m\equiv D\pmod2\).
\end{prop}
\begin{proof}
By Lemma~\ref{jets}(a) the linear systems \(\HH_{n_i}^\C\) on \(\PP^s(\C)\) have no base points. By Bertini's theorem all common zeros in \(\PP^s(\C)\) are simple
for all \(f\in V\) outside a proper algebraic subset. There are \(D\) of them, and the ones that are not real form pairs. So the claim holds for
these \(f\). Transversal zeros are stable, so every transversal system has a neighbourhood in \(V\) in which the number of common zeros on \(S^s\) is the same.
This neighbourhood contains systems of the first kind.
\end{proof}

\begin{prop}\label{many}
For all degrees there is a transversal system with \(m=D\).
\end{prop}
\begin{proof}
We use induction on \(s\ge1\). On \(S^1\) the function \(\cos n\phi\) has \(2n\) simple zeros. Let \(s\ge2\). Take for \(u_1\) the zonal harmonic of degree
\(n_1\) whose axis is the last coordinate axis. On \(S^s\) it is a Gegenbauer polynomial in \(x_{s+1}\), which has \(n_1\) simple zeros in \((-1,1)\) and does not vanish at
\(\pm1\). Take for \(u_2,\dots,u_s\) forms in \(x_1,\dots,x_s\) that form a transversal system on \(S^{s-1}\) with \(2n_2\cdots n_s\) common zeros. They are also harmonic in \(s+1\)
variables. On each of the \(n_1\) parallels where \(u_1=0\) they have \(2n_2\cdots n_s\) common zeros, which are transversal in the parallel. The derivative of \(u_1\) vanishes
along the parallel, but not along the meridian. So the whole system is transversal, with \(2D\) common zeros.
\end{proof}

\begin{prop}\label{few}
Let \(s\ge3\). There is a transversal system with \(m=0\) if \(D\) is even, and with \(m=1\) if \(D\) is odd.
\end{prop}
\begin{proof}
For equal degrees this is \cite[Theorem~4.1]{CZ}. Let the degrees be not all equal. We may assume that \(n_1\ne n_2\), and that
\(n_1\) is even if \(D\) is even. Let \((x,y,t,Y_1,\dots,Y_{s-2})\) be the coordinates in \(\R^{s+1}\). Choose harmonic forms \(u_1,u_2\) in \((x,y,t)\) with the smallest number of common zeros on \(S^2\), which is given by Theorem~\ref{main}.

Let \(D\) be even. Then \(u_1\) and \(u_2\) vanish together only if \(x=y=t=0\). Put \(u_{i+2}=\re(Y_i+\ii x)^{n_{i+2}}\). At a common zero \(x=y=t=0\), so
\(Y_i^{n_{i+2}}=0\) for all \(i\). Hence there is none on the sphere.

Let \(D\) be odd. Then \(u_1\) and \(u_2\) have one pair of common zeros on \(S^2\), and it is transversal. We may assume that these points are \(t=\pm1\). Put
\[u_{i+2}=\re(Y_i+\ii x)^{n}+Y_i\re(t+\ii x)^{n-1},\qquad n=n_{i+2}.\]
This form is harmonic. At a common zero \(x=y=0\), and \(u_{i+2}=Y_i\,(Y_i^{n-1}+t^{n-1})\). Since \(n-1\) is even, \(Y_i=0\) for all \(i\). So the only common zeros on the sphere are
\(t=\pm1\). There the differentials of \(u_1,u_2\) are independent combinations of \(\dd x,\dd y\), and \(\dd u_{i+2}\) is a nonzero multiple of \(\dd Y_i\). So the system is
transversal.
\end{proof}

\begin{prop}\label{between}
Let \(f_1,f_2\in V\) be transversal systems with \(2m_1\) and \(2m_2\) common zeros, \(m_1<m_2\). Every \(m\) with \(m_1<m<m_2\) and \(m\equiv D\pmod2\) occurs for some transversal system in \(V\).
\end{prop}

We combine the \(s\) equations into one function. Let \(X\) be the set of pairs \((x,y)\), \(x\in\C^{s+1}\) and \(y\in\C^s\) both different from \(0\), modulo
\[(x,y_1,\dots,y_s)\sim(\lambda x,\mu\lambda^{-n_1}y_1,\dots,\mu\lambda^{-n_s}y_s),\qquad\lambda,\mu\ne0 .\]
This is a bundle of projective spaces \(\PP^{s-1}\) over \(\PP^s\). To \(f=(u_1,\dots,u_s)\in V^\C\) corresponds the function \(F_f(x,y)=\sum_iy_iu_i(x)\). It is a section of a line bundle on
\(X\), and we get a map \(\Phi\) from \(X\) to the projective space of the dual of \(V^\C\), \(\Phi(x,y)=[f\mapsto F_f(x,y)]\).

\begin{lemma}\label{embedding}
\(\Phi\) is an embedding.
\end{lemma}
\begin{proof}
By Lemma~\ref{jets}(a) it is defined everywhere. Suppose that \(\Phi(x,y)=\Phi(x',y')\). Then there is \(c\ne0\) with \(y_iu_i(x)=c\,y_i'u_i(x')\) for all \(i\) and all \(u_i\).
If \(y_i\ne0\), then \(x'=\lambda x\) by the lemma. Now \(u_i(x')=\lambda^{n_i}u_i(x)\) gives \(y_i=c\lambda^{n_i}y_i'\) for all \(i\), so the two points of \(X\) agree. Suppose that
a tangent vector \((\tau,\eta)\) at \((x,y)\) is mapped to \(0\). Then there is \(c\) with \(\eta_iu_i(x)+y_i\,(\dd u_i)_x(\tau)=c\,y_iu_i(x)\) for all \(i\) and \(u_i\). Since some \(y_i\ne0\),
Lemma~\ref{jets}(b) gives \(\tau=\kappa x\). Then \((\dd u_i)_x(\tau)=\kappa n_iu_i(x)\) and \(\eta_i=(c-\kappa n_i)y_i\), so \((\tau,\eta)\) is tangent to the equivalence class of \((x,y)\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{between}]
The section \(F_f\) is singular at \((x,y)\), that is, \(F_f\) and its differential vanish there, if and only if \(u_1(x)=\dots=u_s(x)=0\) and \(\sum_iy_i(\dd u_i)_x=0\). So \(x\)
is a common zero that is not transversal, and \(y\) is a relation between the differentials. Let \(\Delta\subset V^\C\) be the set of all \(f\) with such a zero in \(\PP^s(\C)\). By
Lemma~\ref{embedding} it is the cone over the dual variety of \(X\). In particular it is closed and irreducible. If \(\Delta\) is a hypersurface, then for all \(f\in\Delta\)
outside a closed subset \(\Delta'\) of codimension at least \(2\) in \(V^\C\) the section \(F_f\) has only one singular point, and the Hessian there is
nondegenerate~\cite[Ch.~1]{GKZ},~\cite{K}. If the codimension of \(\Delta\) is at least \(2\), put \(\Delta'=\Delta\).

Let \(f\in\Delta\setminus\Delta'\) be real. Its only zero \(x\in\PP^s(\C)\) that is not transversal is real. The differentials \((\dd u_i)_x\) have rank \(s-1\), since there is only one relation.
In suitable local coordinates, and after a linear change of the equations, \(u_i=\xi_i\) for \(i<s\) and \(u_s\) is a power series without linear terms; the Hessian of \(F_f\) is nondegenerate
if and only if \(u_s\) contains \(\xi_s^2\). So \(x\) has multiplicity two. For real \(f'\notin\Delta\) close to \(f\) the real common zeros are then the following: one close to each
transversal real zero of \(f\), and two or none close to \(x\).

Since transversal systems are stable, we may move \(f_1\) and \(f_2\) slightly. So we can assume that they are not in \(\Delta\). The real points of \(\Delta'\) form a real algebraic set of
codimension at least \(2\) in \(V\). The union of the lines through \(f_1\) and these points has dimension less than \(\dim V\), so we can also assume that the segment from \(f_1\) to \(f_2\)
does not meet \(\Delta'\). It meets \(\Delta\) in finitely many points. Between them \(m\) is constant, and at each of them it changes by at most \(2\). By Proposition~\ref{upper} always
\(m\equiv D\pmod2\). So all values of this parity between \(m_1\) and \(m_2\) occur.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{higher}]
The restrictions are Proposition~\ref{upper}. The largest value occurs by Proposition~\ref{many}, the smallest one by Proposition~\ref{few}, and the values in between by Proposition~\ref{between}.
\end{proof}

For \(s=2\) the same argument gives a second proof that all values in Theorem~\ref{main} occur, if one starts from the smallest and the largest value.

\sect{What has been verified in Lean}\label{sec:lean}

The proofs in the folder \code{formal} of the \href{https://github.com/arturfse/math/tree/main/05-common-zeros}{project repository} use Lean~4.37.1 and Mathlib. The four theorems of Section~\ref{sec:intro} and all lemmas and
propositions of Sections~\ref{sec:bounds}--\ref{sec:finite} have complete proofs there, for all degrees and without additional axioms. Comparator compared these 20 statements with a separate specification that imports only Mathlib. Six
checkers accepted them, and four deliberately altered specifications were rejected. The comparison ran on macOS without a sandbox. The names in the following table belong to the namespace \code{Zeros.Main}.
\begin{center}\small
\begin{tabular}{@{}llll@{}}\toprule
statement&Lean&statement&Lean\\\midrule
Theorem~\ref{main}&\code{transversal\_classification}&Lemma~\ref{count}&\code{count\_characters}\\
Theorem~\ref{finite}&\code{finite\_classification}&Proposition~\ref{bounds}&\code{transversal\_bounds},\\
Theorem~\ref{explicit}&\code{explicit\_pairs}&&\code{finite\_bounds}\\
Theorem~\ref{deng}&\code{no\_common\_zero}&Lemma~\ref{legendre}(i)&\code{legendre\_numbers}\\
Lemma~\ref{transv}&\code{transversal\_iff}&Lemma~\ref{legendre}(ii)&\code{values\_surjective}\\
Lemma~\ref{orth}&\code{orthogonality}&Lemma~\ref{tame}&\code{tame\_pairs}\\
Lemma~\ref{coprime}&\code{coprime}&Lemma~\ref{zonal}&\code{zonal\_count}\\
Lemma~\ref{algebra}(a), (b)&\code{exists\_frame}, \code{functional}&Lemma~\ref{steps}&\code{levels}\\
Lemma~\ref{algebra}(c), (d)&\code{characters}, \code{characters\_simple}&Lemma~\ref{pole}&\code{low\_pairs}\\\bottomrule
\end{tabular}
\end{center}
The formal proof of Theorem~\ref{deng} follows~\cite{D1}. The others follow the text with two changes. In Lemma~\ref{count} the
splitting into local algebras is replaced by an element \(t\) with \((t^2+1)y=0\) for all \(y\) in the common kernel of the homomorphisms \(A\to\R\). And the fact that \(P_n\)
has \(n\) zeros in \((-1,1)\) is a consequence of Proposition~\ref{bounds}(a), applied to \(P_n(z)\) and \(x_1P_n'(z)\).

Section~\ref{sec:higher}, with Theorem~\ref{higher} and its lemmas and propositions, is not formalized and is proved only in this text. Also not formalized here are the remark at the end of Section~\ref{sec:finite} and the results quoted from the literature, except Theorem~\ref{deng}.

\paragraph{Methodology and contact.}
AI assistants developed the proofs, wrote the Lean code, the programs and this text, and ran the checks. The project coordinator chose the direction of
the work and has not verified the proofs. There has been no independent human review. Please report corrections on
\href{https://github.com/arturfse/math/issues}{GitHub}.

\smallskip
\noindent\emph{Project coordination and correspondence:} Artur Arslanov
(\href{https://github.com/arturfse}{\texttt{github.com/arturfse}})

\end{document}